\documentclass[11pt]{article}
\usepackage[margin=.95in,top=.8in,bottom=.8in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newcommand{\PV}{\operatorname{PV}}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\norm}[1]{\lVert #1\rVert}
\title{Moving a Third Low-Frequency Tag under Unknown Dispersive Calibration}
\author{Lin Tao\\Independent Researcher, Shanghai, China\\ \small \href{mailto:teller.lin@outlook.com}{teller.lin@outlook.com}\quad ORCID: \href{https://orcid.org/0009-0004-1291-515X}{0009-0004-1291-515X}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We determine the sharp fixed-confidence error for a three-reading real Stieltjes experiment with unknown common gain and offset, a prescribed moving third scale, and a positive spectral class with fixed low-energy anchors. For fixed $0<\alpha<1$, the reading scales are $hy,2hy,Hy$, where $h=\delta^{1/(2+\alpha)}$, $y$ is one uniform private seed, and $3h\le H\le H_*$ lies in a fixed low-frequency slab. For a compatible interior class with zero regular linear anchor and nonzero regular quadratic anchor, the radius is uniformly comparable to $\min\{1,H^\alpha\log(1/h)/(1+\log(H/h))\}$. The upper bound follows from the real Hilbert remainder and the exact divided determinant. For the lower bound, an aligned physical gain direction and moment-preserving whole-band Cauchy repairs yield one legal preseed parameter family with exact near-reading fibers. Optimizing this prescribed family gives the order $h^\alpha\log(1/h)$; moving the third tag farther away does not improve that order.
\end{abstract}

\section{Experiment and result}
Low-frequency dispersive response is used in studies of dynamical gravitational response, including \cite{cdgp,solon}. Here we ask a narrower mathematical question for a specified positive Stieltjes class: does moving the third real reading to a different, possibly nonshrinking scale improve the precision of an unknown low-order spectral coefficient when gain and zero must also be inferred? The results below concern the auxiliary observation model itself, and do not assert that arbitrary spectra in the class arise in a gravitational system.

Let $0<\alpha<1$ be fixed. Densities $\rho$ are nonnegative continuous, compactly supported on $[0,\Lambda]$, smooth away from zero, with
\begin{equation}\label{prior}
 \rho(x)=d_0\sqrt x+a x^2+r(x),\qquad
 |r(x)|\le C_r x^{2+\alpha},\qquad 0<x\le x_0 ,
\end{equation}
where $d_0>0$, $C_r>0$, $0<x_0<\Lambda$ are fixed and $a$ is in a fixed compact nondegenerate interval. The real response is
\[
 R_\rho(u)=\PV\int_0^\Lambda\frac{\rho(x)}{x-u}\dd x .
\]
Here $u$ is the Stieltjes argument (the squared-frequency coordinate for a dispersive transform written in frequency). The record is the real upper boundary at positive $u$, not an independent imaginary reading. The fixed calibrated regular finite-part coefficients at $x_*>0$ are $c_0,c_1=0,c_2\ne0$, with the convention
\begin{equation}\label{expansion}
 R_\rho(u)=c_0+c_1u+c_2u^2-a u^2\log(u/x_*)+E_\rho(u).
\end{equation}
Their precise meaning is given in Section 2. Any fixed finite list of ordinary nonnegative integer power moments may also be specified. There is no common derivative or continuity modulus of $r$.

The class is assumed compatible: it contains a baseline of the above form at a nonzero interior $a_0$, with strict weighted remainder slack and a compact control subinterval in $(x_0/2,x_0)$ on which positivity and weighted slack are strict. This permits small smooth signed corrections supported there. This is a substantive admissibility condition, not a claim that arbitrary numerical anchor values are realizable. The gain $g$ lies in a fixed compact interval $[g_-,g_+]$ with $0<g_-<g_+$, and the real offset $b$ is unrestricted. Both persist across the readings.

Let $\delta>0$, $h=\delta^{1/(2+\alpha)}$, $\ell=\log(1/h)$. Choose a deterministic $H\in[3h,H_*]$ where $H_*>0$ is a sufficiently small fixed slab of the compatible class, as constructed below. Draw one privately uniform $y\in[1,2]$ and observe
\begin{equation}\label{data}
 Y_j=gR_\rho(u_j)+b+\epsilon_j,\qquad
 (u_1,u_2,u_3)=(hy,2hy,Hy),\quad |\epsilon_j|\le\delta.
\end{equation}
World $(\rho,g,b)$ is fixed before $y$, but the adversarial errors may be measurable functions of world and seed. The estimator knows $y$ and the design and may use additional independent randomness. For fixed $0<\beta<1/2$, let $r_\beta(\delta,H)$ be the infimum of radii giving worst-world, worst-allowed-error failure probability at most $\beta$.

\begin{theorem}\label{main}
For all sufficiently small $\delta>0$, uniformly for $3h\le H\le H_*$,
\[
 r_\beta(\delta,H)\asymp
 \min\left\{1,\frac{H^\alpha\ell}{1+\log(H/h)}\right\}.
\]
The constants depend on the fixed compatible prior, $\alpha$ and $\beta$, not on $H$ or $\delta$. In particular,
\[
 \inf_{3h\le H\le H_*}r_\beta(\delta,H)\asymp h^\alpha\ell .
\]
\end{theorem}
This includes bounded $H/h$, slowly diverging ratios, fixed powers $H=h^p$ with $0<p<1$, and fixed $H$. No uniform assumption on an exponent $p$ is needed.

\section{The real finite parts and the three-reading upper bound}
Direct integration of the two prescribed cores on $[0,x_0]$ gives
\begin{align*}
 \PV\int_0^{x_0}\frac{\sqrt x}{x-u}\dd x
 &=2\sqrt{x_0}+\sqrt u\log\left|\frac{\sqrt{x_0}-\sqrt u}{\sqrt{x_0}+\sqrt u}\right|,\\
 \PV\int_0^{x_0}\frac{x^2}{x-u}\dd x
 &=x_0^2/2+x_0u+u^2\log(x_0-u)-u^2\log u .
\end{align*}
The first is regular in $u$ at zero on the real positive side. The second contains the indicated logarithm. The regular Taylor coefficients of these cores, including the term $a\log(x_0/x_*)$ in $c_2$, combined with the first three inverse moments of the residual and the separated tail, define the known finite parts in \eqref{expansion}. In particular $c_1=0$ does not mean that an unregularized inverse-square integral of a positive density vanishes. Polynomial division
\[
 (x-u)^{-1}=x^{-1}+ux^{-2}+u^2x^{-3}
              +\frac{u^3}{x^3(x-u)}
\]
gives exactly
\begin{equation}\label{resid}
 E_\rho(u)=u^3\PV\int_0^{x_0}\frac{r(x)}{x^3(x-u)}\dd x+O(u^3).
\end{equation}
The last term has a uniform constant for $u$ sufficiently small: the separated tail is positive and has mass controlled by the given $c_0=\int\rho(x)/x\dd x$, and the analytic core remainders are uniformly bounded by the fixed coefficient caps.

For $u=kz$, on $1\le z\le2$ with $k=H$, or $1\le z\le4$ with $k=h$, split the integral in \eqref{resid} at $k/2$ and $3k$ (respectively $6k$). We take $3H_*\le x_0$ and $h$ small. The outside pieces before multiplication by $u^3$ are $O(k^{\alpha-1})$: the lower part integrates $C x^{\alpha-1}/k$ and the upper part $C x^{\alpha-2}$. In the middle, the change $x=kv$ gives $k^{\alpha-1}$ times a Hilbert transform of a uniformly $L^2$-bounded compactly supported function of $v$. The real principal-value kernel has $L^2$ operator norm $\pi$ (its Fourier multiplier has constant modulus $\pi$ away from zero). Thus
\[
 \int |E_\rho(kz)|^2\dd z\le C k^{4+2\alpha}
\]
on the respective fixed scaled bands. Markov's inequality and a union bound on the common seed give simultaneous bounds $C_\beta h^{2+\alpha}$ at the two near tags and $C_\beta H^{2+\alpha}$ at the third, with probability at least $1-\beta$. No independence between the readings or pointwise uniform Hilbert bound is required.

Put $M=H/h$, $t=hy$, $L=\log(t/x_*)$, $L_2=4\log2/3$, $L_M=M^2\log M/(M^2-1)$. The actual differences
\[
 D_2=\frac{Y_2-Y_1}{3t^2},\qquad
 D_M=\frac{Y_3-Y_1}{(M^2-1)t^2}
\]
satisfy on that event
\[
 D_2=c_2g-ga(L+L_2)+\xi_2,\qquad
 D_M=c_2g-ga(L+L_M)+\xi_M,
\]
where $|\xi_2|\le C_\beta h^\alpha$ and $|\xi_M|\le C_\beta H^\alpha$. These bounds use the actual shared $Y_1$: deterministic noise differences are at most $2\delta$. The determinant separation is strictly positive,
\[
 L_M-L_2\asymp1+\log M\qquad(M\ge3).
\]
Indeed $L_3>L_2$, and $L_M'=M(M^2-1-2\log M)/(M^2-1)^2>0$, with $L_M/\log M\to1$. Solve
\[
 \widehat P=\frac{D_2-D_M}{L_M-L_2},\qquad
 g_{\rm raw}=\frac{D_2+\widehat P(L+L_2)}{c_2}
\]
for $P=ga$ and $g$. Their errors are bounded by $C_\beta H^\alpha/(1+\log M)$ and $C_\beta[h^\alpha+H^\alpha\ell/(1+\log M)]$ respectively. Here $|L+L_2|\le C\ell$, and $\log M\le\ell+\log H_*$ shows that the latter second term dominates $h^\alpha$ up to constants. Clip $g_{\rm raw}$ into $[g_-,g_+]$ and $\widehat P/\widehat g$ into the target interval. Its absolute error on the joint event is at most the required upper, and globally at most the target diameter. This proves the upper of Theorem~\ref{main}.

\section{Moment-preserving real band controls}
We first arrange a genuine lower family with analytic regular remainder near zero. Cut off the low remainder of the compatible baseline below a fixed sufficiently small $\sigma$, retaining the two specified cores. Its three anchor changes are ordinary moments bounded by $C\sigma^{2+\alpha},C\sigma^{1+\alpha},C\sigma^\alpha$; optional ordinary moment changes also tend to zero. On the free compact control interval the functions $x^{-1},x^{-2},x^{-3}$ and the requested distinct ordinary powers are independent after multiplication by $x^3$. A positive smooth window times these rows yields an invertible Gram matrix and fixed smooth signed duals. Repair all changes exactly, using the stipulated slack. Positivity near zero follows from the dominating positive square root and bounded quadratic terms. The resulting legal baseline $\rho_0$ has low remainder zero sufficiently near zero. Similarly use $x^2$ times a fixed cutoff near zero, with exact annular corrections of its three regular anchors and optional moments, to obtain $v_0=x^2$ near zero, changing only the target coefficient by one. The regular anchors are linear; the logarithmic core's finite part is as just computed, not an infinite ordinary moment. By slack the signed family $\rho_0+u v_0$ is admissible for all sufficiently small $|u|$. Choose $H_*>0$ such that $3H_*$ lies inside the common exact core slab, with positive root dominance and all tags legal.

For later use set
\begin{align}
 A_0(u)&=R_{\rho_0}(u)-c_0=c_2u^2-a_0u^2\log(u/x_*)+O(u^3),\\
 A_1(u)&=R_{v_0}(u)=-u^2\log(u/x_*)+O(u^3),\\
 A_G(u)&=A_0(u)-a_0A_1(u)=c_2u^2+O(u^3).\label{AG}
\end{align}
All regular remainders here have derivatives $O(u^2)$ uniformly on this slab: the core real formulas are analytic after the explicit logarithm and all other densities are separated from the origin. These pointwise estimates concern the constructed family only.

\begin{lemma}[Whole-band repair]\label{repair}
Let $p$ be smooth real on $[3/4,9/4]$. For every $\tau>0$ there is $k\in C_c^\infty(1/2,3)$, real, with exact zero inverse moments $1,2,3$ and the prescribed ordinary moments, such that
\[
 \norm{k}_\infty\le C\norm{p}_{C^1},\qquad
 \sup_{1\le y\le2}|R_k(y)-p(y)|\le\tau .
\]
The constant is independent of $p$ and $\tau$.
\end{lemma}
\begin{proof}
Write $A=1/2$, $B=3$, $w(x)=\sqrt{(x-A)(B-x)}$. Extend $p$ by a fixed smooth cutoff to the larger interval and correct it with smooth duals on an interior open interval $J\subset(A,3/4)$, leaving $[1,2]$ unchanged. Impose zero moments of $wp$ against $(x-A)^{-1},(x-B)^{-1},x^{-1},x^{-2},x^{-3}$ and $x^j$ for $j=0,\ldots,m-1$, where $m$ is the highest requested ordinary moment (take $m=0$ if none positive). Distinct poles and polynomial terms give independence on $J$; a smooth weighted Gram inverse furnishes fixed duals. All moment values and the corrected $C^1$ norm are bounded by $C\norm{p}_{C^1}$.

In the following formulas use the corrected extension. Define off the cut $[A,B]$
\[
 N(z)=\frac1\pi\int_A^B\frac{w(x)p(x)}{x-z}\dd x,\qquad
 \omega(z)=\sqrt{(z-A)(z-B)}\sim z,\qquad F=N/\omega .
\]
The upper boundary $\omega_+=iw$, $N_+=N_{\PV}+iwp$ gives $F_+=p-iN_{\PV}/w$. Hence the real jump density is $k_0=-N_{\PV}/(\pi w)$; this is the sign for the kernel $(x-z)^{-1}$. The endpoint conditions $N(A)=N(B)=0$ and analytic numerator near the edges imply $F=O(\sqrt{\operatorname{dist}})$ there and no endpoint atoms or residues. On fixed interior subintervals the principal value is bounded by $C\norm p_{C^1}$ by subtracting the local numerator value; division by $w$ is harmless there. The endpoint estimate gives the same amplitude bound for $k_0$ globally. The Cauchy contour surrounding the cut therefore gives $F(z)=\int k_0(x)/(x-z)\dd x$ (the distant contour vanishes). The numerator's order-three zero at $z=0$ and $\omega(0)\ne0$ give the three zero inverse moments. Decay $N=O(z^{-m-1})$ and $F=O(z^{-m-2})$ imply zero ordinary moments of orders $0,\ldots,m$. Real boundary values on $[1,2]$ equal $p$.

The density $k_0$ is smooth in the open interval and bounded, but need not be smooth across edges. Cut off small edge strips and restore all resulting tiny moment errors exactly by ordinary inverse and power Gram duals on $J$. The removed mass and the correction have arbitrarily small $L^1$ norms, and their support stays a fixed distance from $[1,2]$. Their real transform there is thus uniformly arbitrarily small, while the amplitude remains $\le C\norm p_{C^1}$. This yields the desired smooth compact repair for each positive tolerance. No uniform derivative bound on the repaired density is used.
\end{proof}

Under the change $k(x/H)$ the inverse moment of order $j$ is multiplied by $H^{1-j}$ and ordinary order $j$ by $H^{1+j}$, so the zeros persist exactly. The principal value at $Hy$ becomes $R_k(y)$ by the same variable change. The physical support is $(H/2,3H)$.

\section{Alignment and a legal preseed family}
The main difficulty is the uniform regime where $M$ may grow arbitrarily slowly. Put
\[
 L_h=\log(x_*/h),\quad D_h=c_2/L_h,\quad
 A_C=A_G-D_h A_1 .
\]
For small $h$, $L_h\asymp\ell>0$. Equation \eqref{AG} and the exact near logarithm give
\begin{equation}\label{AC}
 A_C(u)=\frac{c_2}{L_h}u^2\log(u/h)+O(u^3),
\end{equation}
with derivative of the regular remainder $O(u^2)$ uniformly. In particular, the leading gain sensitivity is removed at the near scale, not merely at a predetermined realized seed. For the entire allowed $H$ range,
\[
 H L_h\le C(1+\log M):
\]
if $\log M\ge\ell/2$, use $H\le H_*$; otherwise $H\le\sqrt h$. Consequently the scaled targets on the neighborhood of $[1,2]$ have bounds
\begin{equation}\label{repairbounds}
 \norm{A_C(H\cdot)}_{C^1}\le C H^2\frac{1+\log M}{L_h},\qquad
 \norm{A_1(H\cdot)}_{C^1}\le C H^2 L_h .
\end{equation}
Here the derivative is in the scaled variable; the genuine $O(H^3)$ remainder and its scaled derivative are absorbed by the displayed inequality. A gain chart using only $A_G=O(H^2)$ would not exploit the desired uniform scale separation.

Use the positive scale
\[
 \mathcal A=\min\{1,H^\alpha L_h/(1+\log M)\}
\]
and a fixed interior $g_0$, reference $b_0$. First handle $M\ge M_0$, with $M_0\ge32$ a sufficiently large fixed constant chosen below. In the three coordinates $(G,Q,B)$ take the rectangular box $\mathcal C$ given by
\begin{equation}\label{cube}
 |G|\le r\mathcal A,\quad |Q|\le r\mathcal A/L_h^2,\quad
 |B|\le r\mathcal A h^2/L_h.
\end{equation}
The small $r>0$ is independent of $h,H$. Define the gain-target product difference $P=ga-g_0a_0$ by $P=-D_hG+Q$; $Q$ is just a product-coordinate correction.

Use Lemma~\ref{repair} with tolerance $\tau=\delta/6$ and targets $-A_C(Hy),-A_1(Hy),-1$ on the scaled band, then scale back to physical $x$. Call the three repairs $f_C,f_Q,f_B$. They are fixed once for given $h,H$, independently of coordinates and seed, with supports $(H/2,3H)$ and bounds from \eqref{repairbounds}:
\[
 \norm{f_C}_\infty\le C H^2(1+\log M)/L_h,\quad
 \norm{f_Q}_\infty\le C H^2L_h,\quad \norm{f_B}_\infty\le C.
\]
Define the physical worlds by
\begin{align}
 g&=g_0+G,\quad b=b_0-c_0G+B,\nonumber\\
 g\rho&=(g_0+G)\rho_0+(P-a_0G)v_0+Gf_C+Qf_Q+Bf_B.\label{world}
\end{align}
Division by the positive $g$ preserves $d_0$ and all given anchors and moments, and the target is $a=(g_0a_0+P)/g$. The repaired low remainder is bounded by
\[
 Cr\mathcal A\left[H^2(1+\log M)/L_h+
                 H^2/L_h+h^2/L_h\right]\le Cr H^{2+\alpha}
\]
using $\mathcal A\le H^\alpha L_h/(1+\log M)$, $h\le H$ and the support away from zero at $x\ge H/2$. The actual weighted cap and positivity therefore hold for fixed small $r$ by the reserved margin. Outside the repair slab the genuine small $v_0$ family is legal because its signed coefficient is $O(r)$. Gain and target stay interior uniformly, and the root dominates in the low slab. Smoothness away from zero holds for every repair, however fine the endpoint cutoff needed to reach $\tau$.

The true raw contrast against $g_0R_{\rho_0}(u)+b_0$ at any $u$ is exactly
\begin{equation}\label{contrast}
 G[A_C(u)+R_{f_C}(u)] + Q[A_1(u)+R_{f_Q}(u)]
 +B[1+R_{f_B}(u)] .
\end{equation}
At $Hy$ its modulus is at most $\tau(|G|+|Q|+|B|)\le\delta$ by small $r$. Fix the error rule to cancel that third contrast exactly and to leave the first two uncorrupted. This is a single jointly measurable rule on one prespecified physical family. It is allowed by \eqref{data}; there is no material selected after observing $y$.

\section{Exact near fibers and confidence}
Since $M\ge32$, $u=t$ or $2t$ is below $H/8$. The three zero inverse moments give exactly
\[
 R_f(u)=u^3\int\frac{f(x)}{x^3(x-u)}\dd x,qquad
 |R_f(u)|\le C M^{-3}\norm f_\infty
\]
on the actual support $(H/2,3H)$. In \eqref{contrast} write the near row as $d(u)G+e(u)Q+c(u)B$. Equations \eqref{AC}--\eqref{repairbounds} then imply
\begin{align*}
 |d(u)|&\le C\left[h^2/L_h+h^3+
                   (h^2/L_h)(1+\log M)/M\right]\le Ch^2/L_h,\\
 e(u)&=-u^2\log(u/x_*)+O(h^3+h^2 L_h/M),\\
 c(u)&=1+O(M^{-3}).
\end{align*}
All constants are uniform. Eliminate the offset coordinate by $q=c(2t)/c(t)=1+O(M^{-3})$ and set
\[
 D=d(2t)-q d(t),\qquad E=e(2t)-q e(t).
\]
Then $|D|\le Ch^2/L_h$, and
\[
 E=3t^2 L_h-t^2(3\log y+4\log2)
    +O(h^3+h^2L_h/M+h^2L_h/M^3).
\]
With a single fixed large $M_0$ and sufficiently small $h$, $c(t)\ge1/2$, $E\ge c h^2L_h$ for every seed and every $M\ge M_0$. In particular $|D/E|\le C/L_h^2$. This sharper scale holds because the gain direction was aligned before repairing the third band. It does not require $M\to\infty$.

Fix $s>0$ small independently of $h,H,y$. The exact near-row null shift is
\[
 \Delta G=s\mathcal A,\quad
 \Delta Q=-\Delta G D/E,\quad
 \Delta B=-\Delta G[d(t)-(D/E)e(t)]/c(t).
\]
Substitution shows that both near readings are exactly unchanged. In the normalized coordinates $G/\mathcal A$, $Q L_h^2/\mathcal A$, $B L_h/(\mathcal A h^2)$ the shifts are bounded by $Cs$. In the product coordinate, $\Delta P=-D_h\Delta G+\Delta Q$, so $|\Delta P/\Delta G|\le C/L_h$. For two shifted points still in the box,
\[
 a(\theta+\Delta\theta)-a(\theta)=
 \frac{g\Delta P-(g_0a_0+P)\Delta G}{g(g+\Delta G)} .
\]
Dividing the numerator by $\Delta G$ yields $-g_0a_0+O(1/L_h)$ uniformly, since $P=O(r\mathcal A/L_h)$. The denominator is positive bounded, and $a_0\ne0$; hence the target separation is at least $c s\mathcal A$.

To turn this conditional shift into a genuine private-seed lower bound, draw the normalized coordinates uniformly on their fixed cube $[-r,r]^3$ independently of $y$. This defines one preseed prior on the actual physical worlds \eqref{world}. For each seed, the intersection $I_y=\mathcal C\cap(\mathcal C-\Delta\theta_y)$ has volume fraction at least $(1-Cs/(2r))_+^3$. Choose $s$ fixed so this fraction exceeds $2\beta+\varepsilon_\beta$ with $\varepsilon_\beta>0$. The shifts are measurable by the true near coefficient formulas and their nonzero denominators. At both points of each shifted pair in that intersection the full noisy vector and seed are identical. For radius $R_*<c s\mathcal A/2$, coupling any extra estimator randomness gives sum of the paired failure probabilities at least one. If $F(\theta,y)$ is this conditional failure probability, integration and translation give
\[
 |I_y|\le\int_{I_y}F(\theta,y)\dd\theta+
 \int_{I_y+\Delta\theta_y}F(\theta,y)\dd\theta
 \le2\int_{\mathcal C}F(\theta,y)\dd\theta .
\]
After normalizing and integrating $y$, the average failure over the fixed preseed prior exceeds $\beta$. Thus one fixed world has seed-averaged failure greater than $\beta$. The shift is an analysis of the prior, not an adversary selecting a world after the private draw. This proves the lower for $M\ge M_0$.

For $3\le M<M_0$, no band repairs are necessary. Start at the legal reference and choose $\Delta G=\gamma h^\alpha L_h$, $\Delta P=-D_h\Delta G$, $\Delta b=-c_0\Delta G$, with small fixed $\gamma>0$. Use $\rho_0+(\Delta P-a_0\Delta G)v_0/(g_0+\Delta G)$ in the second world. All anchors remain exactly fixed; both worlds are legal for small $h$, uniformly $M$. The exact raw contrast at every actual tag is $\Delta G A_C(u)$, bounded by $C_{M_0}\gamma[h^{2+\alpha}+h^{3+\alpha}L_h]\le2\delta$ by \eqref{AC}, since $h\le u\le2M_0h$. Midpoint errors make all data identical for every seed. The target separation is at least $c\gamma h^\alpha L_h$, proving this confidence lower for $\beta<1/2$. Since $\mathcal A\le C_{M_0} h^\alpha\ell$ in this range and $L_h\asymp\ell$, the two cases prove Theorem~\ref{main} uniformly.

\section{Scale choice and scope}
Because $M^\alpha/(1+\log M)$ has a positive infimum on $M\ge3$ for fixed $\alpha>0$, the individual lower implies the optimized lower of order $h^\alpha\ell$; $H=3h$ attains the corresponding upper. The exact law also gives constant-order error for fixed $H>0$, and order $H^\alpha$ for a fixed power-separated $H=h^p$, $0<p<1$. It applies between these regimes without additional separation assumptions. The result is conditional on the given compatible anchor-slack class and its small fixed slab, zero regular linear anchor and nonzero quadratic anchor. It does not cover arbitrary tag sets, adaptive design, known gain or zero, exact zero noise, other low response laws or full complex observations. No inference about actual gravitational realization or measurements follows from this positive spectral observation model.

\section*{Use of AI}
This work was developed under the author's direction with extensive assistance from generative AI in mathematical research and manuscript preparation.

\end{document}